\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array}
\usepackage[a4paper,margin=28mm,top=26mm,bottom=25mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[unicode,bookmarksnumbered,breaklinks]{hyperref}
\definecolor{navy}{RGB}{15,53,76}
\hypersetup{colorlinks,linkcolor=navy,citecolor=navy,urlcolor=navy,
pdftitle={An explicit upper bound for the irrationality exponent of e + pi},
pdfauthor={Oleg Shumar},pdfsubject={Diophantine approximation, formalized mathematics}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\overline{\Q}}
\newcommand{\N}{\mathbb N}
\newcommand{\ii}{\mathrm i}

\newcommand{\cH}{\mathcal H}
\newcommand{\cP}{\mathcal P}
\newcommand{\cD}{\mathcal D}
\newcommand{\cM}{\mathcal M}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\one}{\mathbf 1}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\oh}{\operatorname{ht}}
\newcommand{\depth}{d_{\rho}}
\newcommand{\sh}{\operatorname{sh}}
\newcommand{\cut}{\operatorname{cut}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\up}[3]{\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/Transcendence/#1.lean\#L#2}{#3}}

\newcommand{\Msmall}{\operatorname{Small}}
\newcommand{\near}{\operatorname{Near}}
\title{\bfseries\Large An explicit upper bound for the\\[2pt] irrationality exponent of \(e+\pi\)}

\author{Oleg Shumar}

\date{28 December 2026}
\begin{document}
\maketitle
\vspace{-0.8em}
\begin{center}
\small\textit{AI research collaboration:} OpenAI Astra 6.3 Max and OpenAI Dot
\end{center}
\begin{abstract}
Let \(X=e+\pi\). We prove that
\(\lvert X-p/q\rvert\ge q^{-C}\) for every integer \(p\) and every
sufficiently large positive integer \(q\), with
\(C=2^{3\cdot 2^{38}\cdot 10^{2782}}\). Thus \(2\le\mu(X)\le C\).
The exponent is explicit. The threshold for \(q\) is not computed.
We specialize a finite column obstruction from arithmetic tensor geometry
to a one-variable polynomial witness. A Fourier decomposition of Taylor
transport on a logarithmic loop supplies a common denominator.
We estimate the reference error and localization rank separately for
the same transport matrix. This permits a shorter subdivision and,
together with a separate scale for the auxiliary primes, gives the stated
constant. The accompanying Lean formalization proves the endpoint
inequality, irrationality and both bounds for the exponent.

\smallskip
\noindent\textit{Research contributions.} The author formulated the quantitative
research objective, directed the investigation and selected the results.
OpenAI Astra 6.3 Max and OpenAI Dot contributed substantially to mathematical
exploration, proof development, Lean formalization, critical review and
manuscript preparation. The author takes responsibility for the mathematical
claims and the final manuscript.
\end{abstract}


\section{Introduction and statement}
Put \(X=\exp(1)+\pi\). For irrational \(x\), write
\[
 \mu(x)=\sup\left\{\nu\in\R :
  \begin{array}{l}
  \text{for arbitrarily large }q\in\N\text{ there exists }p\in\Z\\
  \text{with }\gcd(|p|,q)=1\text{ and }|x-p/q|<q^{-\nu}
  \end{array}\right\}.
\]

The supremum is in \(\overline{\R}\). Define
\begin{equation}\label{eq:constants}
 s=10^{10},\qquad b=10s^{124},\qquad U=b^2s^{30}=10^{2782},
 \qquad C=2^{3\cdot 2^{38}\cdot U}.
\end{equation}

\begin{theorem}\label{th:main}
There is a natural number \(q_0\ge2\) such that for all \(q\in\N\) with \(q\ge q_0\) and all \(p\in\Z\),
\begin{equation}\label{eq:main}
                  \left|X-\frac pq\right|\ge q^{-C}.
\end{equation}

The number \(X\) is irrational. Moreover,
\[
 2\le\mu(X)\le C, \qquad 2^{2^{9281}}< C<2^{2^{9282}} .
\]
\end{theorem}
The strict interval locates \(C\) only. The lower bound proved here for
\(\mu(X)\) is \(2\).

The conclusion at the endpoint in \eqref{eq:main} is part of the theorem.
A bound on a supremum alone would permit infinitely many violations
at that endpoint. We allow unreduced fractions in \eqref{eq:main}, so a
rational value of \(X\) would itself give such violations. We give no numerical
value of \(q_0\), and the size of \(C\) precludes a useful estimate at
ordinary computational scales.

We take the lift length to be \(m=\lceil H_*\log q\rceil\), where
\begin{equation}\label{eq:scales}
 \tau=2^{35},\qquad H_*=\exp\!\big((16\tau+16)U\big),\qquad
 \log C=24\tau U\log 2 .
\end{equation}
Here \(\tau\) sets the logarithmic size of the auxiliary primes.
The leading cost of the polynomial degree is at most
\(8(2\tau+1)U\) on the logarithmic scale. The choice of \(H_*\)
leaves room both for the remaining height costs and for the accuracy
lost in substitution. Section~\ref{sec:precision} proves the two strict
inequalities that make this choice possible. The board, representation and path in Sections~3--8
are fixed before \(p\) and \(q\) are given. The size of the transport
matrix depends on \(m\).

To the best of our knowledge, no explicit numerical upper bound for the
irrationality exponent of \(e+\pi\) has previously appeared in the literature.
Section~2 explains why qualitative finiteness already follows from an
earlier theorem. Our contribution is the explicit exponent in \eqref{eq:main}.

\section{Prior work and proof dependencies}

Waldschmidt \cite[pp.~265--266]{Wald} distinguishes the question of
irrationality from the problem of bounding the quality of rational
approximations. For \(e+\pi\), Yu \cite{Yu} gives factorial criteria
for rationality and studies obstructions to certain Ap\'ery-type
certificates. Even algebraic independence of \(e\) and \(\pi\), a
consequence of the results in \cite{OAI}, gives transcendence of \(X\)
without specifying an approximation exponent. The verification records
in \cite{MIT} concern those original results.

\paragraph{Why separate approximation theorems do not suffice.}
Fischler and Rivoal exclude Liouville values of \(E\)-functions at
algebraic points \cite[Corollary~1]{FRL}. For an irrational real value at
a rational point, they obtain exponent \(2\) when the Taylor coefficients
are rational \cite[Theorem~1]{FRR}. These statements apply directly to
\(e=\exp(1)\). Using them for \(X\) would require a representation of
the sum satisfying the corresponding hypotheses. For instance,
\(\pi=2\int_0^\infty(\sin t)/t\,dt\) illustrates the distinction in
\cite[Theorem~1]{FRG} between a limit at infinity and a value at an
algebraic argument. The integral alone supplies no such representation.
Likewise the exponent-two theorem in \cite{Curve} requires \(X\) to
belong to the specified field of curve periods. We have no proof of that
membership. The next argument supplies qualitative finiteness for the sum
and is separate from the proof of Theorem~\ref{th:main}.

\subsection*{A qualitative comparison}
For a positive integer scale \(h_j\to\infty\), use the scale construction of \cite{Scale} with its free ultrafilter. In its sequence field, let \(\iota\) be the embedding by constant sequences and \(S\) the field of small parameters. In particular, a bounded sequence of rationals of logarithmic height \(O(h_j)\) gives an element of \(S\). A sequence smaller in absolute value than \(2^{-Dh_j}\) eventually for every \(D>0\) represents zero. The assertion \code{ExpOverLogScaled} at parameter \(1\) gives transcendence of \(\iota(e)\) over the compositum of \(S\) and the image of the field generated over \(\A\) by logarithms of algebraic numbers.

If no positive integer exponent worked in an eventual estimate of the form \eqref{eq:main}, we could choose strictly increasing \(q_j\ge2\) with \(\abs{X-p_j/q_j}<q_j^{-j}\). Set \(h_j=\lceil\log_2 q_j\rceil\). The ratios are bounded and have height at most \(\log q_j+O(1)\). Since \(h_j\le 2\log_2 q_j\), the error is negligible at this scale. Hence \(\iota(X)\in S\). As \(2\pi\ii\) is a logarithm of \(1\), the compositum contains \(\iota(\pi)\) and therefore \(\iota(e)\), a contradiction. The same argument rules out exact equalities along a sequence. This proves the existence of a finite exponent without specifying its size.

\subsection*{The finite route}
The upstream assembly of \code{ExpOverLogScaled} invokes the Kummer character obstruction. Our proof uses two earlier ingredients, the mixed separation estimate and the tensor obstruction, with a finite version of the latter. None of Schanuel's theorem, the Kummer group character obstruction or Proposition~7.1 of \cite{Mon} is invoked in our formal proof. The dependence on other parts of \cite{OAI} is substantial.

An assertion for all sufficiently large \(s\) would not justify the value in
\eqref{eq:constants}. Proposition~\ref{prop:stop} gives the fixed-\(s\) version.
Sections~3--9 explain the proof and its numerical choices. The detailed
constructions are in the Lean supplement. The file
\code{anc/check/crosswalk.tsv} indexes the declarations.

Throughout, \(\log\) is natural on positive reals, \(\A\) denotes the
algebraic numbers in \(\C\), and \(G_K=\operatorname{Gal}(\A/K)\) for a
number field \(K\subset\A\). Heights are absolute logarithmic heights.
For a tuple of algebraic entries we use the projective height of the tuple
with an additional coordinate \(1\), denoted by \(\oh\). We take the maximum
over the entire tuple at each place before summing over places.

\section{The finite column obstruction}\label{sec:stop}

We describe the interface with the exponential lift of \cite{Continuation}.
A board fixes integral column matrices indexed by the time and type of
the instruction. A lift configuration \(\cP\) supplies, among other data,
a valid board, a modulus \(n\), a number field \(K\), a representation
\(\rho\), a finite set of addresses, weights bounded by a fixed integer and
a parameter \(\beta\). Our application has \(\beta=1\). At length \(m\), the input
consists of an algebraic vector \(u\) and a complex row \(E\). Put
\[
 A=b^{50000},\qquad \tau_m=m/1000,\qquad D_m=b^{48000}m.
\]
Here \(D_m\) is the height parameter of the column obstruction, distinct
from the polynomial degree bound \(D_*\) below.

For a complex matrix \(T\), let \(\Msmall(h,T)\) mean
\(|T_{ij}|\le e^h\) for all entries. Write \(\near(R,h;T,U)\) if
some matrix \(Z\) has rank at most \(R\) and
\(\Msmall(h,T-U-Z)\) holds. Row and column permutations preserve these
conditions. Passing to a submatrix can only reduce the rank and the
entrywise maximum.

For an address \(d_0\), argument \(a\) and sign \(\epsilon\), the lift has
matrices \(X_{d_0,a,\epsilon}\) and \(Y_{d_0,\epsilon}\), called letters.
The reference decoder expresses the columns in coordinates prescribed
by the evaluation nodes. A saving decoder uses coordinates at a Galois
embedding and compatible auxiliary data, together called a mode.
A decoder is small at cost \(h\) if both it and its inverse have
entrywise bound \(e^h\).
The five conditions of \code{Tuned} are separation, the two decoder
bounds of cost \(\tau_m\), and two estimates for every mode and letter.
The embedded \(X\)-letter has entrywise bound \(e^{\tau_m}\). After
the prescribed change of grading its difference from the target letter
has entrywise bound \(e^{-Am}\).
Section~\ref{sec:precision} explains why a single threshold works for all modes.

\begin{prop}[Finite obstruction]\label{prop:stop}

Fix a configuration of the finite lift with \(s\ge10^{10}\) and \(A=b^{50000}\),
including the board and the size conditions of \code{Lift.Config}.
For all sufficiently large \(m\) the following conditions cannot hold
together for any \(u,E\).

\begin{enumerate}
\item The input \(u,E\) satisfies \code{Tuned} at length \(m\).
\item There exists a gate for the configuration's deck and representation,
at its prescribed cost and reference multiplier one. This is the lift's
\code{Instrument}, specialized in Section~\ref{sec:gate}.

\item For each address and sign, the whole family of \(X\)-letters over the argument index has joint logarithmic height at most \(\tau_m\). Each associated \(Y\)-matrix has affine height at most \(\tau_m\).
\end{enumerate}
\end{prop}

\begin{proof}
The result assembled in \code{OAI/MinimalColumn.lean} has the following
order of quantifiers. For each \(s\ge10^{10}\), each fixed
valid board of size \(s\), each \(\beta\in\A\) and each fixed weight
bound \(w_{\max}\), \code{NoColumn} asserts
\[
 \exists D_0\in\R\ \ \forall D\ge D_0\ \ \forall\mathcal C\in
 \mathrm{Columns}(\mathcal B),\qquad
 \neg\,\mathrm{Valid}(\mathcal C,\beta,w_{\max},D).
\]
Here \(\mathcal B\) is the board. The adapted implications are
\(\code{NoBraid}\Rightarrow\code{NoApprox}\Rightarrow\code{NoColumn}\),
using \code{assemblyStepReadout} and \code{NoColumn.assemblyStep}.
In \code{NoBraid} the eventual
threshold for the price follows the choice of \(s\) and precedes the
choice of the shape. In \code{NoApprox} one first fixes \(s\), the board
and an injective alphabet on its residues with values on the unit circle.
In both cases the state space is quantified after the threshold. The threshold \(D_0\) may depend on
\(\mathcal B,\beta,w_{\max}\), but is uniform in \(\mathcal C\).

Write \(S_m\) for the state set, \(H\) for the sheet set, \(r_b\) for
the board row count and \(\Lambda_m=D_m/b^{600}=b^{47400}m\).
Table~\ref{tab:valid} lists all six fields of \code{Columns.Valid}. Set
\(R_m=|S_m|/b^{600}\). In the last two rows the rank allowance means that
a matrix of rank at most \(R_m\) can be removed before estimating each
error entrywise.

\begin{table}[htbp]
\centering\small
\caption{Conditions at price \(D_m\) and the data that supply them.}
\label{tab:valid}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.44\linewidth}>{\raggedright\arraybackslash}p{.34\linewidth}@{}}
\toprule
Field & Required bound or witness & Verification in the lift\\
\midrule
\code{wt\_le} & Every weight is at most \(w_{\max}\). &
The fixed register weights satisfy \code{Config.wt\_le}.\\
\code{size} & \(\log|S_m|\le D_m^{1/100000}\). &
\code{Timed.size} from \code{state\_log}.\\
\code{aux\_size} & \(\log|\mathrm{Aux}|\le r_b b^{200}\). &
\code{aux\_log} gives \code{Timed.aux}.\\
\code{height} & At each address the joint affine height over all arguments and entries is at most \(\Lambda_m\). &
\code{finiteIssue} bounds the eight factors of the raw word.\\
\code{reference} & One reference pad, unit and decoder of cost \(\Lambda_m\). The ideal errors have rank allowance \(R_m\) and size \(e^{-D_m^{0.99}}\). &
\code{reference} uses the home mode, \code{near\_ref} and \code{simulate} with \(v=m\).\\
\code{saving} & A clopen set of Haar mass at least \(1/s\). For each conjugation in it the masked errors have rank allowance \(R_m\) and size \(e^{-b^{1000}D_m}\). &
\code{Seed.Saves} gives the modes. \code{saving} uses \code{near\_save} and \code{simulate} with \(v=Am\).\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Fixed rank data.}
Write \(\delta=b^{-80000}\), \(\lambda=1/A\) and let \(w\) denote
the window in \code{Lift/Config.lean}. The seven fields of \code{Tight}
are independent of \(m,u,E\). The first two, \code{hits} and \code{kick},
ask for the prescribed hits on the target and every local \(Y\)-direction.
Both follow from \code{hits} in \code{Lift/Close.lean}, applied using
\code{aim\_small} and \code{localY\_small}. The fields \code{x} and
\code{y} bound three times the absolute coordinate step by
\(\delta n\) and \(\delta w\), respectively, by \code{x\_carry} and
\code{y\_carry}. With \(f_0\) the discarded fraction plus the cell
charge in \code{Config.fee}, the last three demands are
\[
 |V\times\mathrm{Lens}|\,\delta+f_0\le\lambda,\qquad
 |\mathrm{Axis}|\,\delta\le\lambda,\qquad f_0\le\lambda.
\]
Here \(V\) indexes the seed monomials. The waste estimate gives
\(f_0\le\lambda/2\), and the cardinalities of \(V,\mathrm{Lens},\mathrm{Axis}\) are bounded by
\(b,b^{10010},b^{502}\), respectively. This proves
\code{tight\_proven} for the fixed configuration.

\paragraph{Length and accuracy.}
The conditions in \code{Timed} include this rank data, the two size
bounds of Table~\ref{tab:valid} and the inequalities
\[
\begin{gathered}
 8\log|H|\le b^{2000},\qquad 16\lambda\le b^{-600},\qquad
 m\ge1000,\qquad \log|S_m|\le\tau_m,\qquad m\le\Lambda_m,\\
 D_m^{0.99}\le m/2,\qquad b^{1000}D_m\le Am/2 .
\end{gathered}
\]
The remaining three matrix fields \code{grad}, \code{std}, \code{y}
require smallness at cost \(\tau_m\) for the grading (in both
directions), the standard matrices and the raw \(Y\)-letters.
The sheet bound is \code{ports\_log}. For fixed data
\(\log|S_m|=O(1)+\log m\), and \code{grad\_small}, \code{std\_small}
and \code{y\_small} are eventual bounds for finite families of entries.
Also \(D_m^{0.99}/m=b^{47520}m^{-0.01}\to0\) and
\(b^{1000}D_m=b^{49000}m\le Am/2\). Thus \code{Config.timed}
holds eventually, before \(u,E\) are selected.

\paragraph{From the gate to a column.}
The other fields of \code{CanIssue} are the representation bound
\code{SmallRep}, its parameter \(\depth\ge2\), and the height bill
for the gate. In our specialization, \eqref{eq:board} gives
\(\log n\le b^2\), \(\log\depth=b^{110}\log n\le b^{112}\) and
\(\log A\le b^{212}\). As \(c\le b^{42000}\), for \(m>0\)
\[
 cm\log(n\depth A)\le3b^{42212}m
       < b^{47400}m/16=\Lambda_m/16 .
\]
For general configurations of the proposition the corresponding
inequality is \code{drive\_bill}, using \(\log n\le b^{101}\).
The two letter bounds in hypothesis~3 are at most
\(\tau_m\le\Lambda_m/16\). Thus all eight factors, including the
inflated gate factors, have joint height at most \(\Lambda_m/16\).
By \code{MatHeight.list\_prod} their product has joint height at most
\[
 8\bigl(\Lambda_m/16+\log|S_m|\bigr)\le\Lambda_m .
\]
This is the condition \code{Affordable} in \code{valid\_columns}.

The same word is used in the two decoders. The lemma \code{simulate}
combines the errors of the eight factors with the decoding error,
giving rank at most \(16\lambda |S_m|\le R_m\) and error at most
\(e^{-v/2}\). The two values of \(v\) in Table~\ref{tab:valid} therefore
give the required precisions. At each saving conjugation the automorphism
fixes \(\beta\) and a masked pad is available. The conjugated raw entries,
the decoder and its inverse are bounded by \(e^{\Lambda_m}\).
For each address the clean family factors through the prescribed probe
readings with port cost at most \(8\log|H|\le b^{2000}\)
(\code{small\_raw}, \code{port\_play}, \code{saving}).

Consequently \code{Config.finiteIssue} constructs valid columns from
the three hypotheses at every sufficiently large \(m\). Since \(D_m\to
\infty\), the same \(m\) can be required to satisfy \(D_m\ge D_0\).
This contradicts \code{NoColumn}. The implication is
\code{Lift.finiteStop} with the obstruction supplied in
\code{Paper.obstruction}.
\end{proof}

\subsection*{How the geometry controls the rank}
The braid estimate in the column obstruction compares two paths in
a weighted network. The width \(W_0\) is bounded by the semiperimeter of a
polygon covering its support. A smaller width permits a larger
intermediate rank. We record how the constants enter this step in the
adapted \code{Braid} modules. Use local coordinates with
\(0<h\le1/10\), \(0\le d\le1/10\) and
\[
\begin{gathered}
 w=(-1,0),\quad o=(0,-3h/2),\quad t=(4,0),\quad
 a=(2,0),\quad b_*=(3,0),\\
 p=(1,-9h/8),\qquad r=(3-d,-dh/2).
\end{gathered}
\]
For the polygon \(o,w,a,b_*,t,o\), the two sides incident with \(o\)
have total length at most \(21/4\). The other sides have total length
\(5\), so \(W_0=41/8\) suffices. The path through \(p\) satisfies
\[
 |wo|+|op|+|pa|\le
 3+\tfrac12\big((3/2)^2+(3/8)^2+(9/8)^2\big)h^2
 =3+\tfrac{117}{64}h^2 .
\]
This uses \(\sqrt{1+y^2}\le 1+y^2/2\) on the three segments.
Extending the path by \(ab_*\) costs one more unit. Write \(N_0\)
for the local parameter with \(N_0 h^2=1\). The channel cost multiplies the
quadratic term by at most \(10N_0\) and adds at most \(3\).
The resulting excess is at most \(10(117/64)+3=681/32<22\).

It matters that the shorter vertical displacements still separate
the two detours. Write \(w_z=(|oz|+|zt|+|ot|)/2\).
Since \(r\) lies on \(ob_*\), we have
\[
 2(w_{b_*}-w_r)=d\sqrt{1+h^2/4}+1-|rt|
 \ge d(1+h^2/10)+1-(1+d+d^2h^2/4)
 \ge 3dh^2/40 .
\]
The first square-root estimate follows by squaring, using \(h\le1/10\).
Set \(d=s^{-3}\). The saved part has logarithmic cardinality at least
\(N_0/s^2\) by the mask hypothesis in \code{channel\_bound}. Its saving
is therefore at least \(dh^2 N_0/(100s^2)=s^{-5}/100\). This exceeds
\(233s^{-30}+2000s^{-6}+s^{-7}\) for \(s\ge10^{10}\).

For the term of relative rank at most \(s^{-42}\), the excess log cost satisfies
\(22-42\log s\le-41\log s\). Division by \(W_0\) gives the power
\(s^{-8}\). The estimates combine because
\[
 \exp(-s^{-7}/W_0)+s^{-8}\le\exp(-s^{-8}/W_0).
\]
Indeed the difference of the two exponentials is at least
\(e^{-1}(s-1)s^{-8}/W_0\). These are intermediate rank estimates.
Inside \code{NoBraid.assemblyStep} the tensor estimate uses
\(H=s^4D\), \(Q=s^{30}D\) and \(\theta_{\rm br}=s^{-20}\).
In particular \(Q\theta_{\rm br}/s=s^9D\ge s^5D\)
(\code{Braid/Obstruction.lean}).
The resulting board rate \(s^{46}\) is squared in the schedule below.
The exact interfaces from the geometric comparison to valid columns
are indexed in the ancillary crosswalk.

Only two comparisons will be needed to transfer a rational approximation of exponent \(C\). For a degree bound \(D_*\), they are
\begin{equation}\label{eq:budget}
                   1000D_*<H_*,\qquad AH_*<C.
\end{equation}
They leave room for constants depending on the configuration. All of these constants must be fixed before \(q\) is chosen.

\section{Fixing the arithmetic data}\label{sec:arith}
\subsection{One coordinate}
Put
\[
 r_0=X^{-1},\qquad x_0=\pi r_0,\qquad y_0=1-x_0=e r_0,\qquad
 \omega=2\pi\ii,\qquad \theta=(2\ii)^{-1}.
\]
We work over \(K=\Q(\ii)\). We need a transcendental coordinate to construct a derivation. The mixed estimate \code{TateSeparation} in \cite{Mixed}, specialized at \(-1\), states that for every \(d\) there is a \(c_d>0\) with
\[
  \exp(-c_d(1+\oh(\alpha)))\le |2\pi\ii/e-\alpha|
  \qquad(\alpha\in\A,\ [\Q(\alpha):\Q]\le d).
\]
Here \(\oh\) denotes absolute logarithmic height. Taking \(\alpha=2\pi\ii/e\) would contradict this inequality if that number were algebraic. Since
\(2\pi\ii/e=2\ii x_0/(1-x_0)\), the number \(x_0\) is transcendental. We use only this qualitative consequence. No \(c_d\) enters \eqref{eq:constants}.

There is a \(\Q\)-derivation \(\cD\) of \(\C\) with \(\cD x_0=x_0\), obtained by extending the prescription on a transcendence basis. The witness polynomials and scalar are
\[
   d(Z)=1-Z,\qquad u(Z)=-Z,\qquad c(Z)=(1-Z)^2,\qquad
   w=-x_0/y_0 .
\]
In particular \(d(x_0)w=u(x_0)\) and \(d(x_0)y_0=c(x_0)\). The map
\((z_0,z_1)\mapsto(z_0+c(x_0)z_1,-c(x_0)z_1)\) is invertible, and multiplication of the coordinate by \(2\) changes the rational function \(-Z/(1-Z)\) at \(x_0\). The witness has one variable and one row.

\subsection{A prescribed schedule}
Set
\[
 C_{\rm loc}=6,\quad L=s^{92},\quad N=Ls+2,\quad J=3s^{124},
 \quad b=10s^{124}=10^{1241}.
\]
The stride is \(s\), which exceeds \(3^{20}+1\).
The gap factor \(s^{31}\) is at least \(4s^{30}\).
In one variable there are \(j+1\) monomials of degree at most \(j\).
The increase in degree is bounded by \(2(N+1)\). In particular
\begin{align*}
 2(N+1)(s^{31}+1)&\le J,& 3(J+2(N+1)+1)&\le b,\\
 N+J&\le b,& 5(N+1)&\le b.
\end{align*}
Substitute \(s^{124}=s^{93}s^{31}\) and use \(100\le s^{31}\le s^{93}\).
The coefficient \(\ell^1\)-norms of \(d,c\) are at most \(2,4\), respectively.
For \(0\le\ell\le N\) the column estimate is
\((\ell+1)\exp(4(N+1))\le\exp b\).
The size exponent \(125\) in \(b\le s^{125}\) is separate from
the local admission constant \(6\).

\subsection{Primes and interpolation}
We use \(8bs^{30}+2b\) distinct primes with \(\tau\le\log p\le2\tau\).
There is ample room since \(e^{1000}\le b\) and
\(\log b=\log 10+124\log s<3000\). In particular
\(102\log b<\tau\) and \(8bs^{30}+2b\le b^{102}\le e^\tau\).
The explicit Chebyshev estimate of \cite{Mathlib} used in
\code{Supply.lean}, at \(v=e^{2\tau}\), gives
\[
 \pi_{\rm pr}(\lfloor v\rfloor)\ge
 \frac{(v-1)\log 2-\log(v+2)}{\log v}\ge 3e^\tau .
\]
Removing the integers up to \(\lfloor e^\tau\rfloor\) leaves enough primes.
Each chosen \(p\) satisfies \(p\ge17\) and \(p>J+2\).
The board dimensions and the lift use, respectively,
\[
 10610\cdot125\cdot24<\tau,\qquad
 18\,600\,000\,000+80\,003<\tau.
\]
For example, the second inequality, with
\(\log(n/n_2)\ge b\tau\) from Section~4.4, implies that
\( |z|\le n_2\exp(18\,600\,000\,000b)\) gives
\(3|z|\le b^{-80000}n\) (\code{gap\_tame}).
The local proportion below is compatible with this scale since
\(4\cdot4\cdot6\tau\le s^2\log 2\).

At such a prime choose \(J+1\) distinct interpolation points
\(z\in\mathbb F_p\setminus\{0,1\}\). Evaluation on these points is invertible
on polynomials of degree at most \(J\), by the Vandermonde determinant.
The excluded values \(0,1\) are the zeros of \(Z(1-Z)\).
Fix one of the interpolation points. For the cyclotomic multiplier \(\lambda\) of an element of \(G_K\), the shifted point is \(z'=z/\lambda\). The two forbidden values of \(\lambda\) are \(1,z\). Avoiding them gives \(z'\ne1\) and \(z'\ne z\), so the values of the rational function \(-Z/(1-Z)\) are distinct.

To obtain a uniform proportion, take an automorphism carrying \(\zeta_p\) to \(\zeta_p^2\). Its square fixes \(K\), since \(K/\Q\) is quadratic Galois. Among \(\lambda,4\lambda,16\lambda\) at least one avoids both forbidden values. Indeed, these three elements are distinct for \(p\ge17\). The good set is clopen, since the cyclotomic character modulo \(p\) is locally constant. Its three translates cover \(G_K\), of index at most two in \(G_{\Q}\).
Normalized Haar measure in \(G_{\Q}\) therefore gives at least \(1/6\) to
this set, which suffices for \(1/C_{\rm loc}\). This estimate is made
separately for each point. We never multiply these proportions over the points.

The two probe rows of the local packet can be written
\[
    (0,1)\otimes v_J(z'),\qquad
    (1,-z/(1-z))\otimes v_J(z'),\qquad
    v_J(\zeta)=(1,\zeta,\ldots,\zeta^J).
\]
The second direction uses the original point \(z\), even though the
monomials are evaluated at \(z'\). At the identity these are precisely the
top and oblique directions. The frame in Section~4.1 is invertible over
\(\mathbb F_p\) as well, since \(z\ne1\). The interpolation lemmas
\code{surj\_pullA} and \code{surj\_pullB} apply at times \(ks\) and
\(ks+1,ks+2\) for \(0\le k<L\), all at most \(N\). The vanishing and
reachability conditions are those of \code{pullB\_zero},
\code{reachable\_fill} and \code{reachable\_oblique}. Together with
the preceding shifted-point test, these verify the local packet conditions
of \code{admission}. In particular, the finite construction uses the packet
formula here, with no appeal to a theorem excluding packets.

\subsection{From the local conditions to one board}\label{sec:crt}
Separate the primes into groups of sizes \(8bs^{30},b,b\). Write
\(n_1,n_2,n\) for the successive cumulative products. The new board
\(\mathcal B\) has \(r_b=2b^{10000}\) rows and \(c_b=b^{500}\) columns.
Use \(z_b=r_b c_b\) for the cell count, \(h_b=|\mathcal B.M|\) for
the number of input indices, and \(\nu_A,\nu_B\) for the logarithms of
the two payload cardinalities. Set \(\nu=\nu_A+\nu_B\). These symbols
separate the board data from the schedule length \(N\) and the
constant \(U\) in \eqref{eq:constants}.

\paragraph{Finite CRT statement.}
Let \(S\) be the seed, \(I\) the prime index set and \(f\) the
cardinality of the auxiliary set in a local packet. Suppose that a
subgroup \(\Gamma\) fixes both seed fields, \(i\mapsto p_i\) is
injective, \(n=\prod_{i\in I}p_i\), and the expanded board satisfies
\code{Budget} with parameters \(6,f\). If every \(p_i\) satisfies
\code{Admits} for these same parameters and subgroup, then for the
expanded seed \(S'\)
\[
 \bigl(\exists\kappa\in(\Z/n\Z)^\times,\ S'.\mathrm{Activates}(\kappa)\bigr)
 \quad\text{and}\quad
 \exists P_0,\quad\mathcal B.\mathrm{Reference}(P_0)
                 \ \land\ S'.\mathrm{Saves}(P_0).
\]
This is \code{Probe.finiteCRT} in \code{Probe/Global.lean}. Activation
recovers each coordinate vector multiplied by the common unit.
The same pad \(P_0\) works at the reference place and admits compatible
masked pads on a clopen set of mass at least \(1/s\). The masked pad
and the covariance unit may depend on the automorphism.

For our seed both fields are \(K\), so \(\Gamma=G_K\) works. In one
variable \(h_b=J+1\) and \(f=J+(N+1)d_{\rm base}+1\), where
\(d_{\rm base}\le2\). In particular \(h_b\le f\) and \(|W|=3f\).
The proof of \code{Axis.admission} takes the activation unit and the
unit in the two covariance identities to be \(1\) at each prime.
Interpolation gives the packet, the three translates give its mass
bound for each input separately, and \code{transport} gives the two
identities simultaneously for every input at a given automorphism.

\begin{table}[htbp]
\centering\small
\caption{All fields of the finite CRT budget. The names in the last
column refer to \code{Finite25/Width.lean}.}\label{tab:crt}
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.46\linewidth}>{\raggedright\arraybackslash}p{.32\linewidth}@{}}
\toprule
Field & Specialization & Justification\\
\midrule
\code{valid} & The expanded board satisfies \code{Board.Valid}. &
\code{LeanPlan.valid} below.\\
\code{even\_cells} & \(2\mid z_b\). & The factor \(2\) in \(r_b\).\\
\code{prime\_low} & \(p_i>\max(2,L)\) for every \(i\). &
\(L\le b<b^{10610}\le e^\tau\).\\
\code{width} & \(f+h_b\le |W|\). & \code{width\_room} and \(h_b\le f\).\\
\code{padding} & \(z_b\sum_{i\in I}2h_b/p_i\le s^{-30}\). &
\(p_i\ge e^\tau\) and \code{pad\_capacity}.\\
\code{follower} & \(z_b(h_b+f)\log n\le\nu_A+\nu/s^{30}\). &
\code{follows} uses the first product \(n_1\).\\
\code{saving} & \(\nu/s^2\le z_b|I|h_b(\log 2)/12\). &
\code{saving} with local constant \(6\).\\
\code{cover} & \(1/s\le1/12\). & \(s=10^{10}\).\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Validity of the expanded board.}
The schedule supplies \(L=s^{92}\le b\), stride \(s\), and the
bounds on index counts and coefficients. The product construction
gives \(2\le n_1<n_2<n\), \(n_1\mid n\), with both successive log
increments in \([b\tau,2b\tau]\). Thus
\(\log(n/n_1)\le4b\tau\le b^{60}\) and \(\log n_2\le2\log n_1\).
The remaining size estimates in \code{LeanPlan.valid} include
\[
 z_b b\le\nu\le b^{10610},\qquad
 \log\nu\le s^{-30}\log n,\qquad
 \log|\mathrm{Sig}|\le\nu(1+s^{-30}).
\]
They follow from \code{total\_ge}, \code{total\_le}, \code{log\_total}
and \code{sig\_le}. Each of \(n_2/n,n_1/n_2\) is at most \(e^{-b\tau}\).
Even after multiplication by the index count, at most \(b^{10503}\),
each ratio is at most \(s^{-3000000}\), since
\((10503+3000000)\log b\le b\tau\) and \(s\le b\) (\code{tiny}).
With size exponent \(125\) and one row, the width is \(4\).
The four conditions of \code{Narrow} in \code{Width.lean} are
\(10610\le s\), \(2\cdot125\le s\),
\(4\cdot4\cdot6\tau\le s^2\log 2\) and
\(10610\cdot125\log s\le\tau\). These hold by Section~4.3
and \(s=10^{10}\) (\code{ample} in \code{Scale.lean}).
Thus \code{allocateActual} supplies the budget in Table~\ref{tab:crt}.
The application of \code{finiteCRT} in \code{Local.assemble}
produces the activation and pad data for a single configuration with

\begin{equation}\label{eq:board}
 \begin{gathered}
 b\tau\le\log n\le 8bs^{30}(2\tau+1),\qquad |W|\le b,\\
 D_R=n^{|W|}b^{110000},\qquad \depth=n^{b^{110}} .
 \end{gathered}
\end{equation}
The board coordinates are indexed by \(W\). The bound on \(n\)
follows from \(2\tau(8bs^{30}+2b)\le 8bs^{30}(2\tau+1)\).
The register degree \(D_R\) and the cost \(\depth\) of the representation
\(\rho\) are fixed before the approximation is chosen.

For \code{SmallRep} we use the estimates from \code{Lift/Close.lean}.
The register dimension \(r_\rho\) satisfies \(\log r_\rho\le b^{10610}\)
by \code{leaf\_log}. The initial matrix is the identity on the column
factor tensored with the affine action on monomials of degree at most \(J\). Its entries are
integral polynomials in the affine and inverse coordinates of degree at
most \(J\) and coefficient norm at most \(e^{b^3}\).
The register construction gives degree at most \(D_R J\) and
coefficient norm at most \(\exp(b^4 D_R)\) by \code{complexity}.
Since \(\log(D_R+1)\le b^{104}\), \(J\le b\) and
\(\log\depth\ge b^{105}\), these bounds give dimension at most
\(\exp(\depth)\), degree at most \(\depth\) and coefficient norm at most
\(\exp(\depth)\).

\section{The separating row and an exact evaluation}

We give the one-variable form of the witness evaluation. Write
\(J_*=J+(N+1)d_{\rm base}\), where \(d_{\rm base}\le2\) is the degree
bound of the seed data. A track has coordinates \(0,\ldots,J_*\), and
the space indexed by \(W\) consists of three copies of a track. On the
coefficient vector of a polynomial \(P\) of degree at most \(J_*\), define
\[
  \chi_0(P)=\frac{P(x_0)}{y_0^{N+1}},\qquad
  \eta_T=(T-w)\chi_0,\qquad
  \psi_T=T^2\chi_0-\cD\circ\chi_0 .
\]
The last term means that the derivation is applied to each coordinate of
the row \(\chi_0\). Thus the functional identity for \(\psi_T(P)\) using
\(\cD(\chi_0(P))\) holds for rational coefficient vectors, as needed
below. The row is \(E(T)=(\chi_0,\eta_T,\psi_T)\).
For \(v\in(\Z/n\Z)^W\) its evaluation node is
\[
               \lambda_v(T)=\sum_{i\in W} E_i(T)\widehat v_i ,
\]
where the hat denotes the representative in \(\{0,\ldots,n-1\}\).

\begin{lemma}\label{lem:sep}
There is an integer \(T\) for which all the nodes \(\lambda_v(T)\) are distinct.
\end{lemma}
\begin{proof}
Given two different vectors, take the difference of their integer
representatives and group the coordinates into three polynomials
\(P_0,P_1,P_2\). Let \(h\) be the largest index with \(P_h\ne0\).
The coefficient of \(T^h\) in the difference of the nodes is
\(\chi_0(P_h)\ne0\) by transcendence of \(x_0\). Thus each pair excludes
only finitely many integers. The union of these sets is finite.
The Lean proof takes a different first step. It finds a complex evaluation at which
the row entries are rationally independent, and then applies the same
finite root avoidance to the node differences.

\end{proof}

Fix this \(T\) and put \(E=E(T)\). We need separation only for the finite set of vectors, whose cardinality is \(n^{|W|}\). At the chosen \(T\) the minimum distance between two different nodes is positive. Its value may influence \(q_0\).

\subsection*{Encoding each column}
Fix a time \(\ell\le N\) and a degree \(j\le J\). Put
\[
 P_0(Z)=Z^j(1-Z)^{N+\ell+1},\qquad
 P_1(Z)=-Z^{j+1}(1-Z)^{N+\ell}.
\]
These are the one-variable column polynomials obtained from the two
seeds \(1-Z,-Z\) by multiplying by \(Z^j d^{N-\ell} c^\ell\).
Their degrees fit the track because the nonzero term \(c=(1-Z)^2\)
has degree two. The two columns of the first kind, followed by the
column of the second kind, are
\[
 (P_0,0,0),\qquad(P_1,P_0,0),\qquad(0,-\ell P_0,P_0).
\]
If \(R=y_0^\ell x_0^j\), then
\(\chi_0(P_0)=R,\ \chi_0(P_1)=wR\), and
\(\cD R=(\ell w+j)R\) because \(\cD x_0=x_0\).
The three pairings with \(E(T)\) are therefore
\[
                R,\qquad TR,\qquad (T^2-\ell T-j)R .
\]
In what follows \(a\) is the corresponding integer multiplier of \(R\).

Each column selects a register coordinate. On it use the polynomial \(a\theta^j Z^{\ell+j}\), and use zero elsewhere. Its coefficients belong to \(K\), and its degree is at most \(N+J\). The period matrix contributes \(\omega^j\) on the selected register. The relation
\begin{equation}\label{eq:law}
       e^\ell\big(a\theta^j r_0^{\ell+j}\big)\omega^j
                    =(1-x_0)^\ell a x_0^j
\end{equation}
follows from \(e r_0=1-x_0\) and \(\theta\omega r_0=x_0\).
More explicitly, let \(T_{ik}\) be the board matrix at type \(i\)
and step \(k\), \(M_{ij'}\) the selector for column \(j'\), and
\(\mathcal C\) the register period matrix. The row of the polynomial
input belonging to that column satisfies
\[
 e^\ell f_{ikj'}(r_0)\mathcal C= E T_{ik}M_{ij'} .
\]
Both sides vanish off the selected register, and the one remaining
coordinate is \eqref{eq:law}. Consequently the vector \(f\) of these polynomials satisfies the exact lift law at \(r_0\). At \(z=q/p\) its entries are algebraic and still lie in \(K\). We will bound the resulting change in the law on fixed blocks.

\section{A logarithmic loop and its frequency projections}
We now build the transport for the representation in \eqref{eq:board}. This is the part that provides explicit control of the cost. Put
\[
 u_0=42\,000\,000,\quad t=4u_0,\quad
 c=2^{t+100},\quad Y(B)=2^{2t}B .
\]
Here \(u_0\) counts subdivisions of one side. The inequality \(2^{33}\le s\)
and \(t+100\le33\cdot124\cdot42000\) give \(c\le b^{42000}\).
The step has length \(\sqrt 2/u_0\le 3/(2u_0)<\exp(-137/8)\).
Indeed \(\tfrac32(2.72)^{17}\tfrac87<u_0\), and
\(\exp(1/8)\le8/7\).

\subsection{The path and its sheets}
Join \(1,\ii,-1,-\ii,1\) in order in \(\C^\times\), with \(u_0\)
equal steps per side. For a displacement \(\eta=z_{l+1}-z_l\),
\(u_0\eta\in\Z[\ii]\) and both conjugates have modulus at most \(2/u_0\)
before scaling. Let \(L(\gamma)\) denote the difference of endpoints
of a lift through the exponential covering. It is additive and independent
of the initial lift. After rotation each side is \(1+v(\ii-1)\),
\(0\le v\le1\), in the principal logarithm domain, with squared modulus
\(1-2v+2v^2\ge1/2\). Thus \(L\) is \(\pi\ii/2\) on each complete side
and \(\omega\) on the closed chain.

Write \(R_n=\Z/n\Z\), \(\cH=R_n^\times\times R_n\) and \(\chi(z)=\exp(2\pi\ii\widehat z/n)\). The sheet \((g,x)\) corresponds to the frame \(z\mapsto gz+x\). A translation \(a\in\Z\) sends \(x\) to \(x+a\). For \(r\in R_n\) let
\[
 P_r((g,x),(h,y))=\one_{g=h}\,\frac{\chi(r(y-x))}{n}.
\]

\begin{lemma}\label{lem:proj}
For any \(n\ge1\), \(\sum_r P_r=I\) and \(P_rP_s=\one_{r=s}P_r\). Consequently the operation \(\cM(U)=\sum_r P_r\otimes U_r\), with indices re-ordered to put Taylor coefficients last, satisfies
\(\cM(U)\cM(V)=\cM((U_rV_r)_r)\) whenever the rectangular sizes match.
\end{lemma}
\begin{proof}
For fixed linear coordinate, the product entry is
\[
 \frac{\chi(sz-rx)}{n^2}\sum_{y\in R_n}\chi((r-s)y).
\]
The sum is \(n\) at \(r=s\), and zero otherwise by translation by \(1\). The sum over frequencies is evaluated by the same identity. Equivalently, taking \(a=j=0\) in the character sum for a closed
translation gives the resolution of the identity. Bilinearity now gives
the rectangular matrix assertion. This argument does not require a field of residues.
\end{proof}

\subsection{The entire rectangular transport}
Let \(\sh(z)\) be affine translation by \(z\) and let \(a\) range over the integers \(|a|\le A\). The system on the sheets and representation space is
\begin{equation}\label{eq:transport}
 T_a(\gamma)=\sum_{r\in R_n}P_r\otimes
 \left[\exp\left(\frac{a\widehat r L(\gamma)}{n}\right)
                         \rho(\sh(aL(\gamma)))\right].
\end{equation}
Lemma~\ref{lem:proj} and additivity give the composition law. When \(L(\gamma)=j\omega\), the sum is supported on the translation \(x=y+aj\bmod n\) from input \(y\) to output \(x\). The representation factor is \(\rho(\sh(aj\omega))\).

For \(k\ge1\) let \(J_k(F)\) be multiplication by a matrix germ at \(1\) on Taylor coefficients of degrees \(0,\ldots,k-1\), truncated to that range. Set \(M=2^t m\). Let \(\tau_{m,t}\) be the scalar Taylor transport along the chain, halving the length at each step. Explicitly a multiplier \(F\) has block in row \(i\), column \(j\)
equal to \([w^{i-j}]F(1+w)\) for \(i\ge j\), and zero otherwise.
This multiplication is different from the translation between base points.
For a displacement \(\eta\) the step from length \(2l\) to \(l\) has entries \(\binom{j}{i}\eta^{j-i}\) if \(i\le j\), and zero otherwise. Define
\[
 F_{a,r}(z)=\exp\left(\frac{a\widehat r}{n}\log z\right)
              \rho(\sh(a\log z)),\qquad
 U_r=J_m(F_{-a,r})(I\otimes\tau_{m,t})J_M(F_{a,r}).
\]

\begin{prop}[Exact agreement]\label{prop:cut}
The full finite matrix \code{System.full} for this system is \(\cM(U)\). Its cut at offset zero has entries
\begin{equation}\label{eq:cut}
 G_a((g,x,i,v),(h,y,j,w))
  =\one_{g=h}\sum_{r\in R_n}\chi(r(y-x))
                  \frac{(U_r)_{(i,v),(j,\iota w)}}n ,
\end{equation}
where \(0\le v,w<m\) and \(\iota\) includes the first \(m\) input positions in the range of length \(M\).
\end{prop}
\begin{proof}
Near \(1\) the initial and inverse terminal increments are respectively \(\log z\) and \(-\log z\). Taking the Taylor coefficients in \eqref{eq:transport} commutes with the finite sum. In the middle operator the sheet index is unchanged. Hence the two frequency decompositions multiply through the middle factor by Lemma~\ref{lem:proj}. Keeping the indicated columns gives \eqref{eq:cut}. There is exactly one division by \(n\) in that formula.
\end{proof}

\subsection{Recovering the individual coefficients}
The matrix equality also determines the frequency coefficients uniquely.
Fix \(a,i,j,v,w\) in \eqref{eq:cut} and write \(F(z)\) for its entry
from sheet \((1,z)\) to sheet \((1,0)\). If
\(F(z)=\sum_r\chi(rz)f_r\), then
\begin{equation}\label{eq:inverse}
          \sum_{z\in R_n} F(z)\chi(-hz)=n f_h .
\end{equation}
Indeed, interchange the two finite sums and apply the character sum in
Lemma~\ref{lem:proj}. Since \(n\ne0\) in \(\C\), comparison with
\eqref{eq:cut} gives \(f_h=(U_h)_{(i,v),(j,\iota w)}/n\).
This matters when an existence theorem gives only the assembled matrix
and integrality information about a chosen family of coefficients.

\section{One denominator for the spectrum}
Write \(d=\depth\), \(L_0(k)=\lcm(1,\ldots,k)\) with \(L_0(0)=1\), and set
\begin{equation}\label{eq:delta}
 D(M,d)=\prod_{\nu=1}^{d}L_0(\lfloor M/\nu\rfloor),\qquad
 \boxed{\Delta=u_0^{tM}n^{4M+1}D(M,d)^2}.
\end{equation}
A spectrum consists of algebraic coefficients \(\alpha_r\) for all
the indices \(a,i,j,v,w,r\), fixed by \(G_K\), such that the sum in
\eqref{eq:cut} with \(\alpha_r\) in place of the quotient gives the
indicated cut. It also records a positive integer denominator with the
two arithmetic bounds below. By \eqref{eq:inverse} the image in \(\C\)
of each coefficient must equal \((U_r)_{(i,v),(j,\iota w)}/n\).

\begin{prop}\label{prop:spec}
With the data fixed above, for each sufficiently large \(m\) there is a spectrum with denominator \eqref{eq:delta}. For this same spectrum the coefficients satisfy the individual formula
above, and every \(\Delta\alpha_r\) is integral over \(\Z\). For every embedding \(\sigma:\A\to\C\) one has
\[
 0<\Delta\le \exp P,\qquad |\sigma(\Delta\alpha_r)|\le\exp(P)/n,
 \qquad P=cm\log(ndA).
\]
\end{prop}

\begin{proof}
We first clear the coefficients at both endpoints. Put \(\lambda=a\widehat r/n\). The scalar factor \(f(z)=\exp(\lambda\log z)\) satisfies \(zf'(z)=\lambda f(z)\), \(f(1)=1\). Consequently its Taylor coefficients at \(1\) satisfy
\[
             (k+1)f_{k+1}=(\lambda-k)f_k,\qquad f_k=\binom{\lambda}{k}.
\]
For a prime \(p\nmid n\), \(\lambda\) is \(p\)-integral. Approximation by nonnegative integers and continuity give integrality of \(\binom{\lambda}{k}\) in \(\Z_p\). For \(p\mid n\) its denominator has valuation at most
\(k v_p(n)+v_p(k!)\le2k v_p(n)\). Thus \(n^{2k}\) clears \(f_k\).
The corresponding Lean step is \code{phase\_clear} in
\code{FrameBound.lean}, via \code{choose\_cleared}.

The small representation hypothesis gives integral polynomials of degree at most \(d\) in the affine coordinates and their inverse coordinates. On translations these coordinates are constant or linear in \(a\log z\). In a product of positive-degree logarithm coefficients, arrange the degrees in decreasing order \(k_1\ge\cdots\ge k_j\). If their sum is at most \(M\), then \(k_\nu\le\lfloor M/\nu\rfloor\), so the product of the denominators divides \(D(M,d)\).

Each endpoint therefore costs at most \(n^{2M}D(M,d)\). Each scalar Taylor step costs at most \(u_0^M\) by integrality of the scaled increments. The single remaining \(n\) comes from \eqref{eq:cut}. This proves integrality simultaneously. The endpoint coefficients are rational, all increments lie in \(K\), and every \(\alpha_r\) is fixed by \(G_K\).

For the size estimate write \(B_M=2^M\) and let \(r_\rho\) be the matrix dimension. Both endpoint germs are analytic on a neighbourhood of \(|z-1|\le1/2\), since this disc lies in the logarithm slit plane. The choices of \(a,r,i,j\) are finite. Cauchy's inequality gives a single \(R\) bounding the \(k\)-th coefficient by \(R2^k\). Take \(m\) sufficiently large that \(R\le B_M\) and \(r_\rho\le M\). Every endpoint entry then has size at most \(B_M^2\), in all embeddings since it is rational.

The conjugates of each displacement have modulus at most \(1\). Each Taylor step therefore has entries bounded by \(B_M\). A sum over at most \(M\) intermediate indices costs at most another factor \(B_M\). The scalar transport has size at most \(B_M^{2t}\). Each of the two remaining matrix products sums over at most \(r_\rho M\le B_M^2\) indices. Thus
\[
           |\sigma(\alpha_r)|\le B_M^{2t+8}/n .
\]
The least common multiple estimate from \cite{Arithmetic} gives
\(\log D(M,d)\le7M(1+\log d)\). Using \(\log u_0\le t\), \(n\ge1\) and \(d,A\ge2\), we obtain
\begin{align*}
 \log(\Delta B_M^{2t+8})
 &\le t^2M+(4M+1)\log n+14M(1+\log d)+(2t+8)M\log 2\\
 &\le 100(t+1)^2 M\log(ndA)\\
 &\le cm\log(ndA).
\end{align*}
The last step uses \(M=2^t m\) and \(100(t+1)^2 2^t\le c\).
For \(t=168\,000\,000\) one has \(100(t+1)^2\le2^{100}\).
This proves both size estimates. Existence follows by choosing the cleared
entries, assembling them by Proposition~\ref{prop:cut}, and using
\eqref{eq:inverse} for the simultaneous individual identities.
We make no minimality claim for \(\Delta\).
\end{proof}

\subsection*{Joint height and Galois covariance}
The \(n\) roots of unity in \eqref{eq:cut} have absolute value one at every embedding and are integral. Hence the same \(\Delta\) clears every \(G_a\), and \(\abs{\sigma(\Delta G_{a,ij})}\le \exp P\). In homogeneous coordinates multiply the tuple \((1,(G_{a,ij})_{a,i,j})\) by \(\Delta\). All finite-place contributions to its logarithmic height are nonpositive and each archimedean maximum is at most \(\exp P\). The joint affine height is at most \(P\), with no factor counting the entries.

For \(\sigma\in G_K\) the cyclotomic multiplier acts on both sheet coordinates. It preserves their linear-coordinate equality and acts on \(\chi(r(y-x))\) by scaling \(y-x\). As \(\sigma\) fixes \(\alpha_r\), this is precisely the simultaneous permutation of the two sheet indices required for Galois covariance.

\section{Localization and the gate}\label{sec:gate}
We now verify the four conditions on the same family \(G_a\) in
\code{Drive.Gate} with reference precision multiplier one. Galois covariance
and joint height were proved in Section~7. The other conditions are
reference accuracy and localization. Reorder the matrix indices as
\(((g,x),v,i)\), with Taylor index \(v\) and representation index \(i\).
The ideal matrix translates the sheet by \(a\), leaves \(v\) unchanged,
and acts by \(\rho(\sh(a\omega))\) on the representation coordinates.
The reference error must be at most \(e^{-m}\) entrywise.

Put \(r=\#\cH\cdot m r_\rho\). For each integer \(2\le B\le A\) and
\(|a|\le B\), we need a localized matrix \(L_{a,B}\) with
\(\near(r/B,-Bm;G_a,L_{a,B})\) after the above reordering and the
inclusion in \(\C\). Localization means that each block at two fixed
sheets and two Taylor indices is a scalar times the change between the
two tile frames. A nonzero scalar requires the two centers to be equal.
The auxiliary matrices may depend on \(B\), whereas \(G_a\) cannot.

\subsection*{Two estimates on one rectangular matrix}
We specialize the continuation construction of \cite{Continuation}.
Write \(R_*=\max(2,400^{200})\). Our use of the wide radius is confined
to the localization estimate. At scale \(Y=2^{2t}B\) we have
\[
 Y\ge 2B,\qquad Y\ge1000\cdot400^{200}(t+1),\qquad
 Y\ge1000R_*2^t,
\]
since \(1000R_*\le 2^{2000}\le2^t\) and \(t+1\le2^t\).
The chain lies in \(1/2\le |z|\le2\), the puncture set is \(\{0\}\)
and the end maps are identities.

For each fixed \(a,B\) we need
\[
 m\ge Y^{20},\qquad \#\cH\cdot r_\rho\le e^{m/Y^{20}},\qquad
 \Msmall(m/Y^{20},T_a(\gamma))
\]
on direct edges at radius \(R=\exp(Y^{20})\). Here and below, the
endpoints \(x,y\) satisfy \(R^{-1}\le |x|,|y|\le R\) and
\(|x-y|\le\min(|x|,|y|)/2\). Only the endpoints must lie in this
annulus (\code{Edge} in \code{Curves/Localization/Defs.lean}).
Hence the increment equals
\(\log(1+(y-x)/x)\) and has norm at most \(\sum_{j\ge1}2^{-j}/j\le1\).
Equation~\eqref{eq:transport} then gives a bound independent of \(m\) and
of the edge, by continuity on the closed unit disc of increments. The
identity end maps have entrywise norm at most one. Since \(Y\ge 4\) and
the pairs \(B,a\) form a fixed finite set, the required inequalities hold
simultaneously for all large \(m\).

\begin{lemma}[Two estimates for the same transport]\label{lem:one}
Let \(F_a=s_a.\mathrm{full}(m,t,z)\) denote the rectangular matrix
of Proposition~\ref{prop:cut} for the system \(s_a\) on the fixed
chain \(z\), and let \(T_a\) be transport around that chain.
Put \(\mathcal V_{a,B}\) equal to the complex span of
\[
 T_a(\gamma)\otimes H',\qquad
 H'\in\operatorname{Mat}_{m\times M}(\C),
\]
where \(\gamma\) ranges over classes of loops based at \(1\)
represented by \(Y^{20}\) direct edges at radius \(400\), including
stationary steps. For all sufficiently large \(m\), simultaneously
for every integer \(|a|\le A\) and every integer \(2\le B\le A\),
\[
 \Msmall(-2m,\cut_0 F_a-T_a\otimes I_m),\qquad
 \exists U^*_{a,B}\in\mathcal V_{a,B},\quad
       \near(r/Y,-Ym;F_a,U^*_{a,B}).
\]
The matrices \(F_a\) and their algebraic cuts \(G_a\) are independent
of \(B\).
\end{lemma}
\begin{proof}
The joint assertion is \code{GateModel} in \code{Finite25/Split.lean}.
The reference estimate uses disks of radius \(e^{-21/10}\) and the
step bound \(e^{-137/8}\). For example, in a translation from \(2l\)
terms to \(l\) terms, the discarded term of index \(2l+j\) in any
output row \(i<l\) contains a step power of degree at least \(j+l+1\).
After a common bound for the germ is factored out, the logarithm of its
norm is at most
\[
 (7/10+21/10)(j+2l)-(137/8)(j+l+1)
 \le -23l/2-2-j .
\]
Here the binomial coefficient costs at most \(2^{j+2l}\).
Summing the tail costs a factor less than two. The induction in
\code{ShortTrail} propagates the errors with the order halved at each step.
For the second estimate the backward gauge at radius \(400\)
replaces the transport by a combination of short paths with a controlled
loss of rank. The available cost satisfies \(1000R_* M\le Ym\).
To see exactly which matrix each estimate concerns, let
\(R(k,g)\) be the evaluation of the raw passage with disk parameter
\(k\) and backward gauge \(g\), and let \(\Pi\) put the Taylor index
last on both sides. The identity \code{SplitCourse.raw\_eval} gives
\[
             \Pi R(k,g)=s_a.\mathrm{full}(m,t,z)=F_a
             \qquad(k\ge21/10).
\]
In \code{Finite25/Bridge.lean}, \code{splitContinuation} first rewrites
the cut estimate from \code{Passage.directLow} by this identity at
\(k=21/10\). The localization argument then applies \code{Passage.edgeHull} to obtain
an approximant in the allowed span for the localized evaluation.
The difference between that evaluation and the wide raw evaluation
has rank at most \(r/Y\) by \code{SplitCourse.rank}. Applying \(\Pi\)
preserves ranks and entrywise bounds. A second use of the identity,
now at the wide parameter, puts precisely \(F_a\) in the second
estimate. Closure of the chain gives cut offset zero. This is
\code{Loop.model} in \code{Finite25/Loop.lean}.

The finite intersection over \(a,B\) in \code{Loop.create}
(\code{Finite25/Output.lean}) gives a common threshold for the length. At each
such length \code{Loop.Arithmetic.eq\_cut} identifies the single
algebraic family with the cuts of these same \(F_a\), after reindexing.
This proves the last assertion.
\end{proof}

At offset zero the cut selects the first \(m\) coefficient columns for
each input index, preserving the rank and error bounds of
Lemma~\ref{lem:one}. A general translation would mix input columns.

\subsection*{Eliminating boundary columns}
For reference accuracy take \(B=A\). For localization fix \(2\le B\le A\) and \(|a|\le B\). A loop in Lemma~\ref{lem:one} satisfies \(L(\gamma)=j\omega\), and
\(2\pi |j|\le Y^{20}\) by the edge estimate, so \(|j|\le Y^{20}\). Its shift \(aj\) therefore has absolute value at most \(D_B=BY^{20}\). Partition \(0,\ldots,n-1\) into consecutive intervals of width \(T_B=16BD_B\), shortening the last interval if necessary. The size calculation gives
\[
 T_B=2^{4+40t}B^{22}\le A^{60}\le n .
\]
Indeed \(4+40t\le33\cdot124\cdot50000\cdot38\) and \(2^{33}\le s\)
give \(2^{4+40t}\le A^{38}\). Moreover
\(\log(A^{60})\le 60\cdot50000\cdot3000 <\tau\le\log n\).

The configuration and the loop use the same deck with exponents \(b\)
and \(c\), respectively. For \(B\ge2\),
\[
 T_B\le B^{40t+26}\le\min(B^b,B^c),\qquad
 40t+26=6\,720\,000\,026<2^{33}\le\min(b,c).
\]
Also \(\#\cH=n\varphi(n)\le n^2\le(nA)^{\min(b,c)}\).
The tile translations have offsets less than \(T_B\).
This gives both size bounds in \code{Tile.good} via
\code{Grid.useWidth} and \code{Grid.tiles}. At \(B=A\) the bound
\(T_A\le A^{60}\) also gives \code{Config.tileLog}.

Discard input sheets within \(D_B\) positions of either interval boundary.
The discarded proportion is at most

\[
 \frac{2D_B(\lfloor n/T_B\rfloor+1)}n\le\frac1{4B}.
\]
For a point with representative \(y\) the tile frame is the translation
by \(y\bmod T_B\). Retain just those input columns for which
\[
 y\bmod T_B\ge D_B,\qquad
 y+D_B<\min(n,T_B\lfloor y/T_B\rfloor+T_B).
\]
On every retained column, the output representative for a contributing
shift \(aj\) is the ordinary integer \(x=y+aj\) in the same interval.
Thus \((x\bmod T_B)-(y\bmod T_B)=aj\), and the two centers
\((g,x-(x\bmod T_B))\) and \((g,y-(y\bmod T_B))\) agree.
For fixed input and output sheets every summand has the same
representation factor \(\rho(\sh((x-y)\omega))\). A sum of the
corresponding blocks is again a scalar multiple of that factor. Set
the discarded columns of the approximating matrix to zero. This
gives the required localization and changes the matrix by rank at
most \(r/(4B)\), since there are at most that many discarded columns.
Consequently
\[
  \frac rY+\frac r{4B}\le\frac rB,\qquad
  e^{-Ym}\le e^{-Bm},\qquad e^{-2m}\le e^{-m}.
\]
We have obtained the required gate at every sufficiently large length,
with the same algebraic entries at all scales. In the proof of Theorem~\ref{th:main}, \code{Data.offered}
uses \code{Loop.create}. Then \code{Config.instruments} applies
\code{makeGate} to this input. See \code{Finite25/Base.lean},
\code{Conclude.lean} and \code{Assemble.lean} in the same directory.

\section{Transferring finite precision}\label{sec:precision}
Set \(m=\lceil H_*\log q\rceil\). For every sufficiently large \(q\), an approximation violating \eqref{eq:main} has \(5<p/q<6\), since \(5<X<6\). Thus \(p>0\), \(p\le6q\), and \(z=q/p\) satisfies
\[
 |z|\le1,\qquad |z-r_0|=\frac{|X-p/q|}{X(p/q)}< q^{-C} .
\]
We apply the finite lift at the algebraic vector \(f(z)\), holding \(E\) fixed.

\subsection{The degree calculation}
Every entry of \(f\) has degree at most \(N+J\). The register action substitutes an affine map into a monomial of degree at most \(D_R\). Its coefficients, after inserting \(f\), have degree at most
\[
                          D_*=(N+J)D_R .
\]
Indeed a monomial of total degree \(d'\) contributes a product of at most \(d'\) factors of degree at most \(N+J\). Taking coefficients and multiplying by matrices independent of \(z\) preserve this upper bound. Since \(N+J\le b\), \eqref{eq:board} implies
\begin{align*}
 \log(1000 D_*)&\le\log 1000+110001\log b+b\log n\\
 &< \bigl(1/5+8(2\tau+1)\bigr) U\\
 &<(16\tau+16)U=\log H_* .
\end{align*}
The second step uses \(\log b<3000\) and \(b^2s^{30}=U\).
On the other side, \(\log A=50000\log b<U/10\) and \(\log 2>0.69\).
Consequently
\[
 \log(AH_*)<(16\tau+16+1/10)U
        <24\tau U\log 2=\log C.
\]
This proves both inequalities of \eqref{eq:budget}. In particular,
a reduction in the prime scale must pay for the height of the entire
tuple as well as the accuracy of the substitution.

\subsection{A uniform block estimate}
The mode includes a Galois automorphism. Taking a maximum over
all modes as if they formed a finite set would leave a gap. Instead
let \(d_0,a,\epsilon\) index an address, an argument and a sign, and let
\(c_0\in(\Z/n\Z)^\times\) and \(\zeta\) denote the padding parameter and a
residue direction. For a scalar \(k\), write
\[
 B_{k}(Z)=\operatorname{xBlock}\bigl(\operatorname{pad}(c_0),\zeta,\,
              k\,\operatorname{readX}(f(Z),d_0,a,\epsilon)\bigr).
\]
The notation suppresses the five indices. The two needed scalars are
\(1\) and the prescribed signal \(k_{d_0}\). The block operation is the
register polynomial action, and \code{realize} identifies its entries
with evaluations of fixed polynomials. The indexing sets just listed,
including the two register indices, are finite.

Why does this suffice for every mode? Its automorphism fixes \(K\),
and therefore fixes the entries of \(f(z)\) for \(z=q/p\). Its action on
the padding characters factors through the cyclotomic multiplier modulo
\(n\). The lift's exact grading identity puts the signal inside the second
block. By the row identity in Section~5 and \code{solder\_at}, the target
there is \(B_{k_{d_0}}(r_0)\). The two estimates required before routing
are consequently
\begin{align*}
  &\Msmall(\tau_m,B_1(z)),\\
  &\Msmall(-Am,B_{k_{d_0}}(z)-B_{k_{d_0}}(r_0)).
\end{align*}
Routing selects entries from these blocks or inserts zeros. In particular
the residual is bounded entrywise before any matrix size depending on
\(m\) occurs.

For each entry polynomial \(P\), choose a Lipschitz bound at \(r_0\)
on \(|z|\le1\). Such bounds follow by addition and the identity
\[
 zP(z)-r_0P(r_0)=z(P(z)-P(r_0))+(z-r_0)P(r_0)
\]
starting with constant polynomials (\code{lip} in \code{Horner.lean}).
Take their maximum \(K_1\ge0\), so all entries are bounded by
\(2K_1+\max_P |P(r_0)|\). This proves the first estimate eventually.
The differences in the second have modulus at most \(K_1 q^{-C}\).
Since \(K_1\le e^{K_1}\) and \(m\le H_*\log q+1\),
\[
 K_1q^{-C}\le e^{-Am}
 \quad\text{when}\quad
       (C-AH_*)\log q\ge K_1+A .
\]
This holds eventually by \eqref{eq:budget} (\code{budget} in
\code{Threshold.lean}). The finite intersection of these estimates is
implemented in \code{block\_uniform}.

For the decoders, separation in Lemma~\ref{lem:sep} makes the fixed
coordinate maps invertible. The saving maps use twists in the finite group
\(\GL(\mathcal T,\Z/n\Z)\) on the fixed tap index set \(\mathcal T\),
two units modulo \(n\) and a fixed finite set of block indices.
Their matrices and inverses admit a common entrywise bound. Forming
block-diagonal copies, interchanging a map with its inverse, and reindexing
preserve this bound. Thus both decoder estimates hold eventually at cost
\(\tau_m\). These are the reductions in \code{gauge\_uniform} and
\code{fixed\_tuned}. Together they verify all five fields of \code{Tuned}.

\subsection{Joint height}
Fix an address and a sign, and combine every argument, residue direction
and entry of the algebraic \(X\)-blocks into one tuple \((F_i)_i\).
For some \(K_2\) depending on this fixed tuple,
\[
 \oh\big((F_i(z))_i\big)\le D_*\,\oh(z)+K_2.
\]
To see this by induction on the degree, write
\(F_i(Z)=ZG_i(Z)+F_i(0)\). Multiplication of all components of the
tuple \((G_i(z))_i\) by \(z\) adds at most \(\oh(z)\) to its affine
height. Adding the constant tuple costs at most
\(\log 2+\oh((F_i(0))_i)\) by the local triangle inequalities.
At degree zero one takes the height of the constant tuple. This gives
the degree as slope, irrespective of the number of components.
The routed family has no larger height, since repetitions and zeros do
not increase the local maximum with \(1\).

Now \(\oh(q/p)\le\log q+\log 6\), by clearing the rational pair with
\(p\). Take the maximum of the constants over the finitely many
addresses and signs. We have
\[
   D_*\log q+D_*\log6+K_2 \le m/1000
\]
as soon as \((H_*-1000D_*)\log q\ge1000(D_*\log6+K_2)\). This holds
eventually by \eqref{eq:budget}. The \(Y\)-letters are selected from
a fixed algebraic tuple and zeros, so their affine heights are
eventually at most \(\tau_m\) as well.

\begin{proof}[Proof of Theorem~\ref{th:main}]
Fix the local data of Section~4 and the integer of Lemma~\ref{lem:sep}.
For each sufficiently large \(m\), Proposition~\ref{prop:spec} and
Section~\ref{sec:gate} give a gate. Pull this eventual condition and
Proposition~\ref{prop:stop} back along \(m=\lceil H_*\log q\rceil\).
Intersect them with the eventual conditions of this section before
choosing \(p\). There is thus one \(q_0\ge2\) such that a violation
of \eqref{eq:main} at any \(q\ge q_0\) would provide the three
incompatible hypotheses of Proposition~\ref{prop:stop}, using
\(u=f(q/p)\) and the fixed \(E\). This proves the uniform lower bound.

If \(X\) were rational, multiples of its denominator would violate the
bound. For every \(\nu>C\) and \(q>1\), \(q^{-\nu}<q^{-C}\).
Hence no such \(\nu\) enters the supremum of Section~1, even without
requiring coprimality. Dirichlet's theorem gives infinitely many
reduced \(p/q\) with error strictly less than \(q^{-2}\). Their
denominators are unbounded since each bounded range contains only finitely
many such reduced fractions. Thus \(2\le\mu(X)\). Finally,
\[
  2^{9243}<3\cdot10^{2782}<2^{9244}.
\]
Multiplying by \(2^{38}\) and exponentiating with base \(2\) gives
the asserted strict bounds for \(C\).
\end{proof}

\clearpage
\section{Seven stages of the quantitative construction}\label{sec:history}
Table~\ref{tab:stages} lists the parameter changes that successively
reduced the unconditional bound. Each number identifies one stage of the
calculation. Theorem~\ref{th:main} uses the final parameters directly. Put \(C_j=2^{F_j}\), \(K_j=\lceil\log_2 F_j\rceil\)
for \(1\le j\le7\), so that \(C_7=C\).

\begin{table}[htbp]
\centering\small
\caption{Parameter changes and the resulting upper bounds.
The last column is a strict upper index for the double exponential.}
\label{tab:stages}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}clrr@{}}
\toprule
Stage & Parameter change & \(F_j=\log_2 C_j\) & \(K_j\)\\
\midrule
1 & Separate prime scale & \(2^{49}\cdot10^{101000202101}\) & \(335\,515\,408\,998\)\\
2 & Board size and rank bound & \(2^{49}\cdot10^{48472}\) & \(161\,070\)\\
3 & Fewer primes in the first group & \(3\cdot2^{48}\cdot10^{48462}\) & \(161\,037\)\\
4 & Stride, gap and subdivision & \(3\cdot2^{48}\cdot10^{45102}\) & \(149\,876\)\\
5 & Narrower support & \(3\cdot2^{48}\cdot10^{16622}\) & \(55\,267\)\\
6 & Joint choice of height and precision & \(3\cdot2^{48}\cdot10^{2782}\) & \(9\,292\)\\
\midrule
\textbf{7} & \textbf{Lower prime scale} & \(\boldsymbol{3\cdot2^{38}\cdot10^{2782}}\) & \(\boldsymbol{9\,282}\)\\
\bottomrule
\end{tabular}
\end{table}

\begin{prop}[Comparison at one threshold]\label{prop:seven}
For each row \(2^{2^{K_j-1}}<C_j<2^{2^{K_j}}\). In the displayed order the
seven constants decrease strictly, with \(C_7^{1024}=C_6\).
One \(q_0\) works in \eqref{eq:main} for every row.
\end{prop}
\begin{proof}
For the separate prime scale in stage~1 use the integer comparisons
\(2^{6107016}<10^{1838395}\) and \(10^{1936274}<2^{6432163}\).
For \(a=101000202101\), \(k=335515408948\) they imply
\[
 k<\frac{6107016\,a}{1838395}<a\log_2 10
 <\frac{6432163\,a}{1936274}<k+1 .
\]
The other six comparisons use integer powers directly, with at most
\(161\,071\) binary digits. The intervals are disjoint. The last two
values of \(F_j\) differ by a factor \(2^{10}\). Finally, for \(q\ge q_0\)
and every row, \(q^{-C_j}\le q^{-C}\).
\end{proof}

\paragraph{Stages 1--3. Board size and prime counts.}
Stage~1 separates \(s\), the scale of \(\log p\), and the local admission
constant in Section~4. Stage~2 uses the actual width of the discarded
boundary in Section~8. With \(b=10s^{2408}\) the log cost is governed by
\(b^2s^{31}\). The decrease in size also requires increasing the register
degree factor to \(b^{110000}\) and allocating \(b^{48000}m\) for the price.
Stage~3 replaces \(bs^{31}\) primes by \(8bs^{30}\) in the first group.
Here let \(\tau\) denote the scale in the row under consideration.
If \(n_1\) denotes the product of the primes in the first group, then
\[
 \log n_1\ge8b\tau s^{30},\qquad
 2s^{30}\log(n/n_1)\le8b\tau s^{30}.
\]
This retains the ratio needed between the first and final products.

\paragraph{Stages 4--7. Geometry, precision and the final prime scale.}
Stage~4 uses stride \(s\), gap factor \(s^{31}\) and \(750\,000\,000\)
subdivisions per side. It gives \(b=10s^{2240}\), with \(2240=2208+1+31\).
Stage~5 improves a support-width bound from \(100\) to \(11\), allowing
relative rank \(s^{-388}\), length \(s^{784}\) and \(b=10s^{816}\).
Stage~6 uses the width \(41/8\) of Section~3 and the two continuation
estimates of Section~8. They give \(124=92+1+31\) and allow
\(42\,000\,000\) subdivisions per side. Stage~7 keeps these choices.
Bounding \(\log b\) by \(3000\) permits \(\tau=2^{35}\) in place of
\(2^{45}\). Since the final exponent of \(2\) is \(24\tau U\), the
change accounts exactly for the power \(1024\).

\clearpage
\section{Formal verification and use of AI}\label{sec:verification}

\paragraph{Statement and proofs.}
The file \code{anc/src/Printed.lean} imports only Mathlib.
It defines \code{Paper.exponent} and the statement \code{Paper.TheoremOne},
including the choice of \(q_0\) before \(q\) and \(p\).
The proof \code{Paper.theoremOne} combines \code{ELEGANCEMu.verified},
the numerical comparison and the lower bound from \code{MuAdd/Dirichlet.lean}.
For Proposition~\ref{prop:seven}, \code{Paper.timeline} and \code{Paper.seven}
certify the comparisons and deduce all seven bounds from the last one.
The parameter choices are recorded in \code{anc/origin/stages.tsv}.

\paragraph{Shared dependencies.}
The second proof uses \code{Review.viaExact} to obtain the denominator
in \eqref{eq:delta} and the entrywise cut identity for one spectrum.
It bypasses the closing theorems in \code{Finite25.Result} and
\code{Finite25.Certificate}. With \(C\) viewed as a natural number,
\code{Paper.main} gives
\[
  \exists Q\ge2\quad\forall q\ge Q\quad\forall p\in\Z,\qquad
  1\le q^C\abs{X-p/q}.
\]
The auxiliary supremum in \code{Challenge.lean} allows all integer
numerators and excludes zero errors. Irrationality permits passage to
the reduced convention. The two proofs share the column obstruction and
continuation estimates. Their dependency sets have sizes \(109\,500\)
and \(109\,481\), with \(109\,457\) entries in common
and \(109\,524\) in their union.

\paragraph{Lean kernel.}
We built 398 modules with Lean 4.34.1 and Mathlib~\cite{Mathlib}.
The Lean kernel replayed the dependency closure of 14 targets in an
empty environment. Tracing types and proof terms gave \(109\,554\)
constant records. The targets include
the separate checks \code{Paper.obstruction} and
\code{Fourier.Paper.simultaneous}. A clean rebuild reproduced the four
dependency tables byte for byte. The directory
\code{anc/evidence/reproduction/} includes the logs and a separate
statement of Theorem~\ref{th:main} with its own definition of the exponent.

\paragraph{Independent type checking.}
We used Lean4Lean~\cite{L4L}, a separate implementation of Lean's type
checker. In \code{-\kern0pt-fresh} mode it replayed \code{Paper} and its
imports, skipping unsafe and partial declarations. It recorded \(566\,134\)
successful declaration additions.
A separate replay started from an import-free file containing the dependency
closure of the 14 targets and eight further checks. These include
\code{FinalReview.printed}, which states the bound using the supremum
in Section~1. The extracted file contains no unsafe or partial declarations.
Of the \(109\,565\) records in the file, \(2\,332\) were constructors or recursors
regenerated and compared by the checker. This accounts for the
\(107\,233\) additions in that run. The only axioms in the
closure of the 22 targets are \code{propext}, \code{Classical.choice} and
\code{Quot.sound}. The closure excludes \code{sorryAx}, which is present in
the full import environment.
In a test copy we replaced the proof of \code{Paper.theoremOne}
with \code{True.intro}. Lean4Lean rejected the term at the declared type.
The two checkers share the Lean toolchain and object format.
Neither checks the exposition or historical priority.

\paragraph{Reproduction.}
The complete versioned Lean source and reproduction archive is publicly available at
\href{https://elegancemath.com/papers/spectrum-lean-2026-12-28.zip}{ELEGANCE Research Lab (ZIP, 13,149,980 bytes)}.
\newline SHA-256: \texttt{\small a5fbfe68078d085f785e526b9a4ad470204911b3b914200bd4f71186745dca1c}.
All paths beginning with \code{anc/} in this paper refer to that full archive,
which includes the full formalization and the original executable replay instructions.
The Hexagon submission contains a small selection of formal statements and verification records;
it is not a standalone build of the proof.
Both replays used \code{recDepth=2000000} after reaching the default
limit of \(50\,000\). The directory \code{anc/lean4lean/} contains the
instructions, full logs and per-target index \code{targets.tsv}.
See \code{anc/README.md} for build commands and
\code{anc/check/interfaces.tsv} for the source locations of
Tables~\ref{tab:valid} and~\ref{tab:crt} and Lemma~\ref{lem:one}.

\paragraph{Use of AI and research tools.}
In addition to the contributions described in the abstract,
\href{https://elegancemath.com/}{ELEGANCE} helped screen parameter choices
for Section~\ref{sec:history}. Lean checks the inequalities without using
the search output. Codex assisted with the Lean interfaces, numerical
comparisons, verification, reproducibility checks and manuscript revision.

\par


\medskip
\begin{thebibliography}{99}\small\raggedright

\bibitem{Wald}
M.~Waldschmidt, \href{https://webusers.imj-prg.fr/~michel.waldschmidt/articles/pdf/odp.pdf}{\emph{Open Diophantine problems}},
Moscow Math. J. \textbf{4} (2004), no.~1, 245--305.

\bibitem{Yu}
R.~Yu, \emph{Tail Criteria, No-Go Audits, and Ap\'ery-Type Certificate Obstructions for the Irrationality of \(e+\pi\)}, \href{https://arxiv.org/abs/2606.17303}{arXiv:2606.17303} (2026).

\bibitem{FRL}
S.~Fischler and T.~Rivoal, \emph{Values of \(E\)-functions are not Liouville numbers},
J. \'Ec. polytech. Math. \textbf{11} (2024), 1--18. DOI 10.5802/jep.249.
\href{https://arxiv.org/abs/2301.01158v3}{arXiv:2301.01158v3}, Corollary~1.

\bibitem{FRR}
S.~Fischler and T.~Rivoal, \emph{Rational approximations to values of \(E\)-functions},
\href{https://arxiv.org/abs/2312.12043v2}{arXiv:2312.12043v2} (revised 2025), Theorem~1.

\bibitem{FRG}
S.~Fischler and T.~Rivoal, \emph{Relations between values of arithmetic Gevrey series, and applications to values of the Gamma function},
J. Number Theory \textbf{261} (2024), 36--54. DOI 10.1016/j.jnt.2024.02.016.
\href{https://arxiv.org/abs/2301.13518}{arXiv:2301.13518}, Theorem~1.

\bibitem{OAI}
OpenAI, \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/docs/382.md}{\emph{Arithmetic tensor geometry, periods and transcendence}},
scope of the Lean formalization, family 382 (December 2026).
See also the manuscripts
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Arithmetic-tensor-geometry-December-11-2026/paper.pdf}{\emph{Arithmetic tensor geometry}} and
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Schanuels-conjecture-December-11-2026/paper.pdf}{\emph{Schanuel's conjecture}},
both dated 9 December 2026.
All references to this repository use revision
\texttt{0a7d702ba75db81ba09de7600adeefcd637588c1}.

\bibitem{Scale}
OpenAI, Lean sources in \cite{OAI} for the comparison in Section~2.
\up{Arith/Scale/Defs}{40-L62}{Scale predicates},
\up{Shared/Logs}{32-L39}{logarithm field},
\up{Exponential/LogScaled}{19-L21}{\code{ExpOverLogScaled}},
\up{Proofs/ExponentialPi}{89-L91}{existence of scales} and
\up{Proofs/ExponentialAndLogarithmIndependence}{163-L167}{assembly of the scaled theorem}.

\bibitem{Mixed}
OpenAI, Lean sources in \cite{OAI} on mixed exponential estimates.
\up{Exponential/ME/Spec}{19-L27}{Separation and \code{TateSeparation}},
\up{Exponential/ME/Source}{196}{assembly of the separation estimate}.

\bibitem{Arithmetic}
OpenAI, Lean sources in \cite{OAI} for
\up{Arith/Lcm}{24-L40}{products of least common multiples} and
\up{Arith/AlgHeight/Defs}{34-L47}{projective and affine heights}.

\bibitem{Continuation}
OpenAI, Lean sources in \cite{OAI} on continuation and the exponential lift.
\up{Curves/Continuation/Spec}{81-L85}{\code{System.full}},
\up{Curves/Continuation/Conclusion}{81-L95}{original continuation argument},
\up{Drive/Defs}{147-L160}{\code{Gate}},
\up{Exponential/Lift/Build}{194-L206}{valid columns} and
\up{Exponential/Lift/Close}{370}{original closure argument}.
For the adapted declarations see \code{anc/check/crosswalk.tsv}.

\bibitem{Mon}
OpenAI, \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Monodromy-and-algebraic-relations-among-periods-December-11-2026/paper.pdf}{\emph{Monodromy and algebraic relations among periods}},
9 December 2026, p.~39. The reference to
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Monodromy-and-algebraic-relations-among-periods-December-11-2026/build/main.tex\#L3046-L3055}{Proposition~7.1 (Mean order bound)} identifies an excluded result.

\bibitem{MIT}
A.~V.~Sutherland, \href{https://math.mit.edu/~drew/schanuel/}{\emph{Verification files for Lean proofs of Schanuel's conjecture and related results}},
MIT, December 2026. See the entry on algebraic independence of \(e\) and \(\pi\).

\bibitem{Curve}
A.~V.~Sutherland, \href{https://math.mit.edu/~drew/leopoldt/\#curveperiodapproximation}{\emph{Verification files for Lean proofs of Leopoldt's conjecture and related results}},
MIT, December 2026. See the OpenAI statement
\code{irrationality\_exponent} under \code{CurvePeriodApproximation}.

\bibitem{Mathlib}
The Mathlib Community, \emph{Mathlib4},
\href{https://github.com/leanprover-community/mathlib4/commit/d13f23b723b8a846827a245b89c10fc7d3f11612}{revision \texttt{d13f23b723b8a846827a245b89c10fc7d3f11612}}.
The prime supply estimate uses
\href{https://github.com/leanprover-community/mathlib4/blob/d13f23b723b8a846827a245b89c10fc7d3f11612/Mathlib/NumberTheory/Chebyshev.lean\#L815-L818}{\code{Chebyshev.pi\_ge'}}.

\bibitem{L4L}
M.~Carneiro, \emph{Lean4Lean: Verifying a Typechecker for Lean, in Lean},
\href{https://arxiv.org/abs/2403.14064}{arXiv:2403.14064} (2024).
For this verification we built
\href{https://github.com/digama0/lean4lean/commit/0985461090fdbfc0d69aaf3454bbf9fc25679431}{Lean4Lean revision \code{0985461090fdbfc0d69aaf3454bbf9fc25679431}}
with Lean 4.34.1.

\end{thebibliography}
\end{document}